\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[letterpaper,hmargin=1in,top=.87in,bottom=.94in]{geometry}
\usepackage{xcolor,needspace,graphicx}
\definecolor{linkblue}{HTML}{174E83}
\usepackage[colorlinks,allcolors=linkblue,breaklinks=true]{hyperref}
\hypersetup{pdftitle={Three probability values in Letac's dice problem},pdfauthor={twinheterodox}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\coef}[1]{[x^{#1}]}
\newcommand{\eqn}[1]{\eqref{eq:#1}}
\newcommand{\ck}[1]{\texttt{#1}}

\title{\bfseries\LARGE Three probability values in Letac's dice problem}
\author{twinheterodox\\[-1pt]\small Prepared with Codex}
\date{December 17, 2026}
\begin{document}
\maketitle
\begin{abstract}
Letac asked whether two independent dice with finite integer supports must both be fair if all attainable sums are equally likely. Suppose each die assigns at most three different positive probabilities to its labels. We prove that in any counterexample the probabilities on each die form a basis over \(\Q\) of the same cubic field, which has exactly one real embedding. We also prove that some total must occur in at least five ways. Thus Letac's conjecture holds in this setting if every total has at most four representations. The number of labels on either die is unrestricted.
\end{abstract}

\section{How many pairs can give the same total?}

A die with a thousand labels might use just three probabilities. All the red labels are equally likely, all the blue labels are equally likely, and all the green labels are equally likely. We may choose the numbers of labels of each color, the integers printed on them, and the probability per label of each color. Can we give some labels a better chance than others on two such dice, yet make every attainable sum equally likely when we roll them independently?

Here a \emph{die} is a random variable with finite support in \(\Z\). Its \emph{labels} are the distinct integers in its support, and it is \emph{fair} if all its labels are equally likely. A representation of a total is an ordered pair of labels, one from each die, giving that total. Gaps between attainable totals are allowed. Letac conjectured that a uniform sum forces both dice to be fair, however many probabilities they use. Ghidelli dates the question to around 1969~\cite[\S1]{ghidelli}.

The least total occurs just once. If the dice are fair, any total with two representations is already too likely. On loaded dice several less likely pairs could together match the probability of the least total. We prove two restrictions on how this could happen.

\begin{theorem}[The field of probabilities]\label{thm:field}
Let two independent dice each use at most three distinct positive probabilities. Suppose their sum is uniform on its support and at least one die is unfair. Each die then uses exactly three probabilities. The three probabilities on each die form a basis over \(\Q\) of the same cubic field \(K\), and \(K\) has exactly one real embedding.
\end{theorem}

\begin{theorem}[Five representations]\label{thm:five}
Under the hypotheses of Theorem~\ref{thm:field}, some total has at least five representations. Equivalently, for two independent dice using at most three positive probability values each, if the sum is uniform on its support and each total has at most four representations, both dice are fair and every attainable total occurs just once.
\end{theorem}

Theorem~\ref{thm:field} places no bound on the number of representations. We leave open the existence of a counterexample with three probabilities on each die and a total represented five or more times.

\subsection{Why finding the right probabilities is only part of the problem}\label{sec:handintro}

Divide the probabilities on each die by the greatest one on that die. Call the resulting numbers \emph{weights}. Each pair contributes the product of its two weights. If the sums are uniform, the weight of every attainable total is one. Indeed, the least total has weight at most one, and the total of two most likely labels has weight at least one.

Consider the unique real root \(a\) of \(X^3+X^2+3X-1\), about \(0.296\), and set
\[
 b=1-a,\qquad u=\frac{1+a^2}{2},\qquad v=\frac{b^2}{2}.
\]
Suppose the weights are \(1,a,u\) on the first die and \(1,b,v\) on the second. Every one of the nine kinds of pair can participate in a total of weight one. The pair of weight \(1\) suffices by itself. The four equalities
\begin{equation}\label{eq:sample}
\begin{aligned}
 a+b&=1,              &u+v+ab&=1,\\
 u+ub+av&=1,          &u+v+av+uv&=1
\end{aligned}
\end{equation}
cover all eight other kinds. Here a lone \(u\), for example, means a label of weight \(u\) paired with one of weight \(1\). Each identity follows on reducing powers of \(a\) by the cubic.

Can we assign integer labels so that such equalities work at \emph{every} total? Each label must pair with every label of the other die. A choice that works at one total therefore has consequences at other totals. In Section~\ref{sec:hand} we show how this rules out the example when each total occurs at most four ways.

\subsection{Earlier results and the two steps of the proof}

Long's field bound~\cite[\S7, (9)]{long} gives degree at most six when each die uses three probabilities. A totally real field already forces fairness~\cite[Theorem~1]{real}, \cite[\S2]{long}. Long also excludes two probabilities against three with no limit on representations~\cite[\S3 and Appendix~A]{long}. We show that in the remaining three-against-three case each triple must be linearly independent over \(\Q\), and that degrees four, five and six are all impossible.

When each total occurs at most twice, Long~\cite[\S5]{two} proved fairness if one die uses at most three probabilities, with any partner. Davis and OpenAI Codex~\cite{davis} subsequently reported a proof for two representations with no restriction on the probabilities. Our earlier result~\cite[Theorem~1]{four} allows three representations with at most two probability values against four. Theorem~\ref{thm:five} treats three against three and allows a fourth representation.

For the field bound, translate each die's smallest label to zero. The first label \(f\) of weight below one turns out to be the same on both dice. Write \(a\) for its weight on the first die. We study the first five multiples of \(f\). Two labels off this progression could add to a total on it, as \(17+23=40\) illustrates when \(f=10\). In degree at least four, a single formal power series controls all four classes of lighter labels. A change in one coefficient would force a change twice as large in a sequence of zeros and ones. This rules out the intervening pairs and lets us exclude every degree above three.

In degree three we lose the independent coefficient of \(a^3\). In fact, Corollary~\ref{cor:off} shows that \emph{every} counterexample must use two labels off the progression to make at least one of \(2f,3f,4f,5f\). We therefore count these pairs along with all the others. Under the four-representation bound the first appearances of the weights leave 518 possible tables. We eliminate them by following the order of the labels and counting pairs of representations on sums and on differences. Both proofs use finite exact calculations.

\section{From label weights to a single generator}\label{sec:field}

Assume throughout the proof that we have a counterexample under the hypotheses of Theorem~\ref{thm:field}. Translate the minimum label of each die to zero. Let \(A,B\) be the two polynomials whose coefficients at the labels are their weights, with zeros elsewhere. Write \(A_i=[x^i]A\) and similarly for other polynomials. By independence,
\[
                          C=AB
\]
has all coefficients in \(\{0,1\}\). We call such a polynomial \emph{binary}. This is the polynomial formulation of the problem~\cite[Conjectures 1.1 and 1.2]{ghidelli}. Each extreme total has only one representation. Hence both dice have weight one at both ends, so \(A,B\) are monic and have constant term one. Call a label of weight one a \emph{unit} and a label of smaller positive weight \emph{lighter}.

All the weights are algebraic integers. Indeed the roots of the monic factors are roots of \(C\), and their elementary symmetric functions are algebraic integers. Formal division in \(B=C/A\) and \(A=C/B\) shows that the two lists of weights generate the same number field \(K\). On each die, dividing the weights by their sum over labels recovers the probabilities. Thus the field generated and the dimension of the rational span are unchanged on passing between probabilities and weights.

Let \(f>0\) be the least lighter label on either die. In the coefficient of \(x^f\) in \(AB\), all terms except \(A_f\) and \(B_f\) are integers. Since a lighter term occurs, the coefficient must be one and the integer terms vanish. In particular
\begin{equation}\label{eq:first}
                 a=A_f,\qquad b=B_f=1-a,\qquad 0<a,b<1.
\end{equation}
Both dice are unfair. Also \(a,b\) are irrational, since a rational algebraic integer is an integer.

\subsection{A nonreal embedding}

We recall the argument of \cite[Theorems 1 and 3]{real} and \cite[\S2]{long}. Its exchange of second-die labels will be used again in Section~\ref{sec:crossing}. Let \(N=C(1)\) be the number of attainable sums and let \(d_h=\sum_{i-j=h}A_iB_j\) be the weight of difference \(h\). We have
\begin{equation}\label{eq:squares}
             \sum_h d_h=N,\qquad \sum_h d_h^2=\sum_s C_s^2=N .
\end{equation}
Indeed \(i+j=i'+j'\) if and only if \(i-j'=i'-j\), and exchanging \(j,j'\) preserves the product of the four weights.

Suppose \(K\) were totally real. For every nonzero \(d_h\), the average of \(\sigma(d_h)^2\) over the embeddings \(\sigma\) of \(K\) would be at least one. The geometric mean is at least one because the norm of \(d_h\) is a nonzero integer. Applying the embeddings to \eqn{squares} and averaging would give at most \(N\) indices with \(d_h>0\). Cauchy--Schwarz in \eqn{squares} gives at least \(N\) such indices, with equality only if all their weights are one. This contradicts \(d_0\ge 1+ab\). Hence \(K\) has a nonreal embedding. Since \(K\subset\mathbb R\), we have \([K:\Q]\ge3\).

\subsection{Why each die needs three independent weights}

For a set of labels \(S\), its \emph{indicator polynomial} is \(\sum_{j\in S}x^j\). The product of two indicators counts pairs with a given sum. First consider pairs from two rolls of the \emph{same} die.

\begin{lemma}\label{lem:six}
If a die in our pair has three weight classes, the six unordered products of its three class indicators, including their squares, are linearly independent over \(\Q\).
\end{lemma}

\begin{proof}
Let \(P_0,P_1,P_2\) be the class indicators in order of first occurrence. The support of \(P_0\) contains both endpoints \(0,m\). A dependence among the six products forces one of two patterns, proved in Appendix~\ref{sec:indicators}. Both put the last label of the second class at \(m-f\). But the other die has label \(f\) by \eqn{first}. The pair \((m,0)\) already fills total \(m\), leaving no room for \((m-f,f)\), with the dice ordered as here.
\end{proof}

The point of the lemma is that a small rational span on one die forces a dependence of just this kind on the other. We adapt the argument of our earlier paper~\cite[Theorem~4]{four}.

Suppose the weights on the first die span only two dimensions. Dimension one was excluded by \eqn{first}. Write \(A=U+aV\) for rational polynomials \(U,V\) with \(U_0=1,V_0=0,V_f=1\). Then \(K=\Q(a)\). Following Long~\cite[\S3]{long}, the span of the coefficients of \(B\) is stable under multiplication by \(a\). Indeed
\[
                         aB=(C-UB)/V .
\]
In the formal Laurent expansion every coefficient on the right belongs to that span, since \(B_0=1\). The span contains one, so it is all of \(K\). There are at most three weights on the second die. Thus \(K\) is cubic and those three weights form a basis.

Set \(\tau=U/V\), a nonconstant rational function, and write the minimal polynomial of \(a\) as \(m(X)=X^3+c_2X^2+c_1X+c_0\). The divided difference of \(m\) at \(a,-\tau\) gives
\[
 B=\frac{C/V}{a+\tau}
   =H\big(a^2+(c_2-\tau)a+\tau^2-c_2\tau+c_1\big),
 \qquad H=\frac{-C}{V m(-\tau)} .
\]
Thus the coordinate polynomials of \(B\) in the basis \(1,a,a^2\) span the same space as \(H,H\tau,H\tau^2\). Changing to the three weights of the second die as a basis gives its three class indicators. Their six products must lie in the span of the five functions \(H^2\tau^j\), \(0\le j\le4\), contradicting Lemma~\ref{lem:six}. This works in either order of the dice.

\subsection{The first lighter weight generates the field}

We can now write
\begin{equation}\label{eq:classes}
                  A=P_0+aP_1+uP_2,\qquad B=Q_0+bQ_1+vQ_2 ,
\end{equation}
where each family consists of the three disjoint class indicators in order of first occurrence. Both \(1,a,u\) and \(1,b,v\) are linearly independent over \(\Q\). Let \(p,q\) be the first labels of weights \(u,v\). Exchange the dice if needed so that \(f<p\le q\).

\begin{lemma}\label{lem:generator}
The field \(K\) is \(\Q(a)\).
\end{lemma}
\begin{proof}
Put \(L=\Q(a)=\Q(b)\). If \(K\ne L\), both \(u\) and \(v\) lie outside \(L\), since each die generates \(K\). At total \(p\) the first \(u\) occurs once, paired with zero. Its only possible companion outside \(L\) is the first \(v\). Hence \(p=q\) and \(u+v=h\in L\).

Write
\[
       R=\frac{P_0+aP_1}{P_2},\qquad S=\frac{Q_0+bQ_1}{Q_2}.
\]
Then \(C/(P_2Q_2)=(R+u)(S+h-u)\) is quadratic in \(u\) with leading coefficient \(-1\). Linear independence of constants over \(L\) persists over \(L(x)\), by clearing denominators and comparing coefficients. Thus \(u\) has degree two over \(L\) and \(S+h-R\) is its trace, a constant. In a rational basis of \(L\) beginning with \(1,a\), the coordinate of \(a\) in \(R-S\) is
\[
                         \frac{P_1}{P_2}+\frac{Q_1}{Q_2}.
\]
Both summands start with \(x^{f-p}\), so their sum has a pole at zero. This contradicts constancy.
\end{proof}

\section{What a fourth independent power would force}\label{sec:high}

Assume for now that \([K:\Q]\ge4\). Now \(1,a,a^2,a^3\) are linearly independent over \(\Q\). Our aim is to read the equations at \(f,2f,\ldots,5f\) as if all labels lay on that progression. We first locate the two new classes. We then use the extra coordinate available in degree four to control what can happen between the multiples of \(f\).

\subsection{Where the new weights first appear}

We claim that
\begin{equation}\label{eq:orders}
                 p=2f,\qquad q\in\{2f,3f\}.
\end{equation}
At \(2f\) the only product of two lighter weights is \(ab=a-a^2\), occurring once. If \(p>2f\) its quadratic term could not be canceled. If \(p<2f\), the first \(u\) forces \(q=p\) and \(u+v\in\langle 1,a\rangle_{\Q}\), by independence of \(1,a,u\). Now the equation at \(2f\) expresses \(a^2\) in the span of \(1,a,u,v\). Hence \(u,v\) are quadratic polynomials in \(a\) with opposite nonzero leading coefficients. At \(p+f\) the products \(ub,av\) occur once each, and \(uv\) cannot yet occur. The cubic terms in \(ub+av\) add, while every other term has degree at most two. This is impossible.

Thus \(p=2f\). If \(q>2f\), the equation at \(2f\) makes \(u\) monic quadratic in \(a\). For \(q<3f\), the equation at \(q\) would put \(v\) in the span of \(1,a,a^2\). But at \(3f\) the product \(ub\) occurs once, and its cubic term requires a new weight at that very total. This also rules out \(q>3f\), proving \eqn{orders}.

\subsection{One series controls the four lighter classes}

Divide each lighter class indicator by the corresponding unit indicator. These quotients record departures from shifted copies of the units. For example, if \(P_1=x^fP_0\), then \(P_1/P_0=x^f\), however irregular the unit labels are. Define integral formal power series
\[
                 T=P_1/P_0,\quad Y=P_2/P_0,\quad
                 Z=Q_1/Q_0,\quad W=Q_2/Q_0 .
\]
The constant terms of the denominators are one. By \eqn{classes},
\begin{equation}\label{eq:prod}
                  (1+aT+uY)(1+bZ+vW)\in\Q[[x]] .
\end{equation}

\begin{lemma}\label{lem:one}
Each of \(Z,Y,W\) is a formal power series in \(T\) over \(\Q\), with
\[
       Z=T+O(T^2),\qquad Y=T^2+O(T^3),\qquad
       W=T^{q/f}+O(T^{q/f+1}).
\]
Here \(O(T^j)\) means divisibility by \(T^j\) in the formal parameter.
\end{lemma}

\begin{proof}
First suppose \(1,a,u,v\) are independent. In a rational basis starting with these entries, the coordinates of \(a,u,v\) in \eqn{prod} vanish. Their linear terms are \(T-Z,Y,W\), respectively. Once \(T\) is given, the three equations therefore determine \(Z,Y,W\) one coefficient at a time. All products of two series with zero constant term use only earlier coefficients. We can solve the same three equations first with an indeterminate in place of \(T\) and then substitute the actual series. Uniqueness identifies the answers, and \eqn{orders} gives the stated leading terms. This covers \(q=3f\), since \(u\) is then monic quadratic and the equation at \(3f\) puts a nonzero cubic term into \(v\).

In the dependent case \(p=q=2f\). At \(2f\), \(u+v\) has quadratic coefficient one, so the dependence makes \(u,v\) themselves quadratic in \(a\). Their leading coefficients agree since the cubic term of \(ub+av\) at \(3f\) must vanish. Thus both equal \(1/2\).

The linear terms now give only two equations. A third comes from the cubic coordinate, one order later. Put \(Z=Tz,\ Y=T^2y,\ W=T^2w\), where each new series has constant term one. Take the coordinates along \(a,a^2,a^3\) in \eqn{prod} in the power basis and divide by \(T,T^2,T^3\), respectively. The parts free of an explicit factor \(T\) give
\[
                 1-z,\qquad (y+w)/2-z,\qquad (w-yz)/2.
\]
The remaining terms are multiples of \(T\), including any contribution from \(uvYW\) after reduction in the field. At each positive degree the first equation determines the next coefficient of \(z\). The second then gives the sum of the next coefficients of \(y,w\), and the third gives their difference. The same substitution and uniqueness argument applies.
\end{proof}

\subsection{Why the intervening labels cannot contribute}

Write \(T=x^f L\), so \(L_0=1\). The key point is that if a new coefficient of \(L\) enters the first lighter class once, it enters the second one twice, from the two factors of \(L^2\). We need to check that earlier terms cannot hide this change.

\begin{lemma}\label{lem:blocks}
We have \(L_f=0\) and \(L_i=0\) whenever \(0<i<3f\) and \(f\nmid i\).
\end{lemma}

\begin{proof}
Write \(F=P_0,\ G=x^{-f}P_1,\ H=x^{-2f}P_2\). All three are binary and start with one. Lemma~\ref{lem:one} gives
\begin{equation}\label{eq:twice}
 G=FL,\qquad H=F\left(L^2+\sum_{s\ge1}c_s x^{sf}L^{s+2}\right).
\end{equation}
For \(0<i<f\), induction gives \(H_i=F_i+2L_i\) if \(L_1,\ldots,L_{i-1}\) vanish. The only even difference between binary digits is zero. Hence \(L_i=0\) and \(F_i=G_i=H_i\). At \(f\), both \(F_f\) and \(G_f\) vanish since \(P_1\) contains \(f\) and \(P_2\) contains \(2f\). Thus \(L_f=0\).

Continue in increasing order at \(i=jf+k\), where \(j=1,2\) and \(0<k<f\). Previously known nonzero coefficients of \(L\) are confined to multiples of \(f\). Thus
\begin{equation}\label{eq:block}
                      H_i=\sum_{h=0}^{j} H_{hf}F_{i-hf}+2L_i .
\end{equation}
Indeed, in the parentheses in \eqn{twice} the new coefficient enters only through \(L^2\). The coefficients at \(0,f,2f\), when needed, agree with those of \(H\) since \(F_0=1\) and \(F_f=F_{2f}=0\).

At most one of \(F_k,F_{f+k},\ldots,F_{jf+k}\) is one. A unit at \(k\) already puts lighter labels at \(f+k,2f+k\) by the first block. For \(j=2\), a unit at \(f+k\) puts a lighter label at \(2f+k\), since \(G_{f+k}=F_{f+k}\) by the preceding block and \(L_f=0\). The sum in \eqn{block} is therefore binary, so again \(L_i=0\).
\end{proof}

\begin{lemma}\label{lem:clean}
Every representation of any of \(f,2f,3f,4f,5f\) uses two multiples of \(f\). All five totals occur.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:one} and~\ref{lem:blocks}, the four quotients \(T,Y,Z,W\) have no terms at nonmultiples below \(4f\). Consequently any supported label \(i<4f\) on either die has a unit on that die at some \(i-hf\ge0\) with \(h\ge0\). This follows by multiplying its quotient by its unit indicator, or taking \(h=0\) for a unit.

Each of the first four totals contains a lighter contribution. Use \(a\), \(ab\), \(ub\), and finally \(uv\) if \(q=2f\) or \(av\) if \(q=3f\). No pair of units can give any of these totals. A representation by nonmultiples would let us shift both labels down to units. Their sum would still be a positive multiple of \(f\) at most \(4f\), which is impossible.

At \(5f\) we have \(uv\) when \(q=3f\). When \(q=2f\), the products \(ub+av\) at \(3f\) sum to less than one since \(u,v<1\) and \(a+b=1\). Hence a label at \(3f\) is present. Pair it with the opposite label at \(2f\). This proves that \(5f\) too contains a lighter contribution.

The downward shift works again unless the larger label is \(4f+k\) with \(0<k<f\). The other label is then a unit at \(f-k\). For instance, if \(f=10\), a proposed pair \(47+3\) excludes units at \(7,17,27,37,47\) on the first die. In general, on the side of the larger label the unit indicator \(D\) satisfies
\begin{equation}\label{eq:fivezeros}
                      D_{k+jf}=0\qquad (0\le j\le4).
\end{equation}
The last lighter class on this die starts at \(rf\), \(r=2\) or \(3\). Its quotient is supported on multiples of \(f\) below \(5f\) by the two preceding lemmas, since it starts with \(T^r\). So it cannot supply \(4f+k\).

For the first lighter class, the as yet uncontrolled coefficients of \(L\) at \(3f,\ldots,4f-1\) could matter. Let \(E\) be the part of \(L\) at nonmultiples in this range. For either lighter class on this die, say the one starting at \(hf\), \(h=1\) or \(r\), its indicator divided by \(x^{hf}\) has the form
\[
          D\left(L^h+\sum_{s\ge1}d_s x^{sf}L^{h+s}\right).
\]
Below degree \(4f\) the only terms in parentheses off the progression are \(hE\). An extra positive multiple of \(f\) would shift \(E\) out of range. By \eqn{fivezeros} the coefficient at \(3f+k\) of the displayed series is therefore \(h\coef{3f+k}DE\). Both this number for \(h=1\) and its multiple by \(r\) are binary digits. They must both vanish, so the first lighter class cannot supply \(4f+k\) either.
\end{proof}

\subsection{Five equations finish the field bound}\label{sec:fiveeq}

Put \(A^{(j)}=A_{jf}, B^{(j)}=B_{jf}\). Lemma~\ref{lem:clean} gives exactly
\begin{equation}\label{eq:five}
 A^{(j)}+B^{(j)}+\sum_{i=1}^{j-1} A^{(i)}B^{(j-i)}=1
                   \qquad (1\le j\le5).
\end{equation}
Since no unit is possible at these labels, \(A^{(j)}\in\{0,a,u\}\), \(B^{(j)}\in\{0,b,v\}\). We have \(A^{(1)}=a,\ B^{(1)}=b,\ A^{(2)}=u\).

\begin{itemize}
\item If \(B^{(2)}=v\), then \(u+v=1-ab\). At \(3f\) the choices \((0,0),(a,b),(u,v)\) for the two new entries are impossible. Indeed \(ub+av<1\) and
\[
              ub+av\ge\min(a,b)(1-ab)>ab.
\]
The last inequality follows from \(1-ab>\max(a,b)\). In each of the other six choices, eliminating \(v\) gives a linear equation for \(u\) with coefficient \(1-2a\) shifted by an integer, nonzero since \(a\) is irrational.
\item If \(B^{(3)}=v\) and \(B^{(2)}=cb\), \(c=0,1\), we have
\[
           u=1-ab-cb,\qquad v=1-ub-cab-A^{(3)}.
\]
This again gives six choices.
\end{itemize}

For each choice, there are nine possibilities at \(4f\) and nine at \(5f\). Substitute the expressions for \(u,v\) in the last two equations of \eqn{five} and clear denominators. The minimal polynomial of \(a\) must divide their greatest common divisor. The program \ck{checks/check\_five.py} computes all \(12\cdot9^2=972\) common divisors over \(\Q\). None is zero. Together they have just sixteen distinct monic irreducible factors, eight linear, six quadratic and two cubic. The cubics are
\begin{equation}\label{eq:cubics}
                  X^3+X^2-5X-1,\qquad X^3-4X^2+4 .
\end{equation}
Both have discriminant \(592\). The second calculation in \ck{checks/check\_by\_interpolation.py} solves the first two nontrivial equations by determinants. The common denominator has degree at most one and the numerators degree at most three. After multiplication by the square of that denominator the last two equations have degree at most six, so seven integer samples determine each.

In particular no factor of degree at least four occurs. Since \(K=\Q(a)\) and \(K\) has a nonreal embedding, its degree must be three. It has one real embedding and a nonreal conjugate pair. Each triple of independent weights is now a basis, as is its rescaling by the reciprocal of the sum of the weights. This proves Theorem~\ref{thm:field}.

\subsection{An intervening pair is necessary}\label{sec:off}

In the cubic case we have lost the argument that excludes intervening labels. The five equations tell us more. In any counterexample some intervening pair \emph{must} occur. For instance, if the first lighter labels are at \(10\), one of \(20,30,40,50\) must be made using two labels ending in nonzero digits. This conclusion has no bound on representations.

\begin{corollary}\label{cor:off}
In a counterexample as in Theorem~\ref{thm:field}, one of \(2f,3f,4f,5f\) has a representation by two labels neither of which is divisible by \(f\). In particular \(f>1\). The statement also holds measuring labels back from the two maxima, with the first lighter position measured from that end.
\end{corollary}
\begin{proof}
Suppose no such representation occurs. At \(2f\) the product \(ab\) cannot be completed with \(a,b\) alone, since \(a\) is cubic. After an exchange let \(A^{(2)}=u\). If \(B^{(2)}=v\) or \(B^{(3)}=v\), the calculation in Section~\ref{sec:fiveeq} applies. The same products ensure occupancy at \(3f,4f,5f\) as in Lemma~\ref{lem:clean}. Here we only use the positions of \(u,v\) on the progression. Either may also occur earlier off it. Both cubics in \eqn{cubics} are totally real, an impossibility.

Otherwise \(B^{(2)}=cb\), \(c=0,1\), and \(B^{(3)}\in\{0,b\}\). With \(u=1-ab-cb\), test
\[
                  ub+cab+A^{(3)}+B^{(3)}=1 .
\]
Among the twelve choices only \(c=0,\ A^{(3)}=0,\ B^{(3)}=b\) gives an irreducible cubic with a root in \((0,1)\), namely \(X^3-2X^2+3X-1\). Here \(ub=a\), \(0.43<a<0.44\), and \(0.75<u<0.76\). At \(4f\) the known contribution is \(ab\), so \(A^{(4)}+B^{(4)}=u\). At \(5f\) we already have \(ub=a\), to which we add \(aB^{(4)}+bA^{(4)}\). The choice \(B^{(4)}=b\) fails since \(0<u-b<a\). The three remaining possibilities give the following amounts for \(A^{(5)}+B^{(5)}\).
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
\((A^{(4)},B^{(4)})\) & Amount at \(5f\) & Consequence\\
\midrule
\((u,0)\) & \(1-2a\in(0,a)\) & Forces \(v=1-2a\)\\
\((0,v)\), \(v=u\) & \(1-a-au\in(0,a)\) & Every positive choice is larger\\
\((a,v)\), \(v=u-a\) & \(1-a-ab-av\in(0,1/4)\) & Every positive choice exceeds \(0.30\)\\
\bottomrule
\end{tabular}
\end{center}
The first line contradicts independence of \(1,b,v\). The short calculation in \ck{checks/check\_late.py} verifies the twelve choices and the rational bounds. Reflecting each die about the midpoint of its support reverses the order of the totals and proves the last assertion.
\end{proof}

\Needspace{11\baselineskip}
\section{From a cubic field to finitely many tables}\label{sec:tables}

We now prove Theorem~\ref{thm:five}. Assume from here on that each attainable total has at most four representations. We know \(K=\Q(a)\) has degree three. Corollary~\ref{cor:off} tells us exactly why the preceding five-equation calculation cannot be used on its own. This time we count \emph{all} representations at a total, including those using intervening labels.

\subsection{Counts and shifts}

Return to \eqn{classes} and abbreviate the indicators on the two dice by \((F,P,R)\) and \((J,Q,S)\), respectively. The products in the following table count representations. The margins give the weights.
\begin{equation}\label{eq:grid}
\begin{array}{c|ccc}
    &1&b&v\\\hline
 1&D=FJ&j=FQ&y=FS\\
 a&i=PJ&k=PQ&g=PS\\
 u&r=RJ&\ell=RQ&z=RS
\end{array}
\end{equation}
For example, \(r_n\) counts representations of \(n\) by a label of weight \(u\) and a unit. When discussing a single total we omit the subscript. Put \(w=ab\). Apart from a unit pair on its own, every occupied total gives a \emph{row} of eight nonnegative integers with
\begin{equation}\label{eq:row}
   ia+jb+ru+yv+kw+\ell ub+gav+zuv=1,\qquad
   i+j+r+y+k+\ell+g+z\le4 .
\end{equation}
The count \(D\) is binary and \(D_f=D_{2f}=0\), since \(a\) and \(w\) already contribute to those totals. One \(a\) and one \(b\) fill a row, so they cannot both be among the extra terms completing a positive partial sum.

We will need to know how many of the four places at a total have already been taken. The first occurrence of a product is easy. For instance \(k_{2f}=1\). At a later total the following identity transports information from smaller totals. For indicators \(U,V\) starting at \(f\),
\begin{equation}\label{eq:shift}
 UV=x^f(UJ+FV)-x^{2f}D+(U-x^fF)(V-x^fJ).
\end{equation}
If the last two factors vanish up to high degree, their product vanishes through an even longer range.

\begin{lemma}\label{lem:copy}
Let \(U,V\) be indicator polynomials starting at \(f\). Suppose \(UJ=FV\) below degree \(2f\) and \(UV\) has coefficients at most one below degree \(3f\). Then \(U=x^fF,\ V=x^fJ\) below degree \(2f\). In particular \((UJ)_{2f},(FV)_{2f}\le1\).
\end{lemma}
\begin{proof}
At a first departure \(f+d\), \(0<d<f\), the two changes must agree since \((U-x^fF)J=F(V-x^fJ)\) through this degree. Both cannot be negative, since \(F_d=J_d=1\) would give two unit pairs at \(d\). Two positive changes give both \((f,f+d)\) and \((f+d,f)\) in \(UV\), contradicting the bound at \(2f+d\). At \(2f\) the copies from smaller indices contribute zero since \(D_f=0\), leaving only the new digits.
\end{proof}

\subsection{When the second die is late}\label{sec:late}

Recall that \(p\le q\) are the first labels of weights \(u,v\). The case \(p=2f<q\) needs particular care. At \(2f\) there is one \(w\), one \(u\) paired with a unit, and at most two extra contributions. Thus
\begin{equation}\label{eq:U}
                       u=1-w-Ea-Gb,\qquad E,G\ge0,\quad EG=0.
\end{equation}
The coefficient of \(a^2\) in \(u\) is one. Write \(t\) for that in \(v\), necessarily nonzero by independence of \(1,b,v\). Below \(3f\) none of \(ub,av,uv\) occurs. Comparing quadratic coordinates in \eqn{row} gives \(r+ty=k\) there, also valid for unit and empty totals. Below \(2f\) we have \(i=j\).

Thus below \(3f\) the counts \(r,k\) must agree until \(v\) appears. To exploit this, compare
\[
          P/x^f,\quad Q/x^f,\quad R/x^{2f},\quad S/x^{2f}
          \qquad\text{with}\qquad F,\quad J,\quad F,\quad 0
\]
in degrees less than \(f\). At any first departure \(d\), the first two changes agree, say \(\delta\in\{0,1\}\), by the argument of Lemma~\ref{lem:copy}. At \(2f+d\) we have
\begin{equation}\label{eq:delta}
 k=D_d+2\delta,\qquad r=D_d+R_{2f+d}-F_d,\qquad y=S_{2f+d}.
\end{equation}
If \(\delta=1\) then \(F_d=J_d=0\). At \(f+d\) the counts \(i=j=D_d+1\) contribute \((D_d+1)(a+b)=D_d+1\) by themselves. Hence \(D_d=0\). If \(y=0\), then \(r=k\) and the change \(R_{2f+d}-F_d=2\delta\) forces both sides to be zero. There would be no departure. Hence a first departure in this block occurs precisely at \(d=q-2f\) if \(q<3f\), and there is none if \(q\ge3f\).

\paragraph{If \(q<3f\).}
At this first departure \(y_q=1\). For \(\delta=0\) we have \(r_q\ne D_d\) by \(t\ne0\), with the difference at most one in absolute value. For \(\delta=1\) we have \(r_q=R_{2f+d}\). Thus
\begin{equation}\label{eq:triples}
   (\delta,D_d,r_q)\in\{(1,0,0),(1,0,1),(0,1,0),(0,0,1),(0,1,2)\}.
\end{equation}
A second test comes one step later,
\begin{equation}\label{eq:next}
                   \ell_{q+f}=r_q+\delta,\qquad g_{q+f}=1,\qquad z_{q+f}=0.
\end{equation}
Indeed in \(RQ=x^f RJ+R(Q-x^fJ)\), the last product contributes exactly \(\delta\), since \(R\) begins at \(2f\) and the other factor first can differ from zero at \(f+d\).

\paragraph{If \(q\ge3f\).}
The copies up to the end of the block give \(E=0,\ G=Q_{2f}=c\in\{0,1\}\) in \eqn{U}. Here \(P_{2f}=0\) since \(R_{2f}=1\), and \(D_f=0\). The next two rows satisfy
\begin{equation}\label{eq:late}
\begin{array}{c|cccc}
       & k & \ell & g & z\\\hline
 3f    & c & 1 & 0 & 0\\
 4f    & i_{3f}+j_{3f} & c+r_{3f} & y_{3f} & 0 .
\end{array}
\end{equation}
In addition \(r_{3f}=R_{3f}\le1\) and \(y_{3f}=S_{3f}\). To check the table, \(P-x^fF\) starts strictly after \(2f\), and \(Q-x^fJ\) at or after \(2f\). Thus \eqn{shift} gives the \(k\) column since \(D_f=D_{2f}=0\). For the next column use
\[
         RQ=x^f r+x^{2f}j-x^{3f}D+(R-x^{2f}F)(Q-x^fJ).
\]
The errors start at \(3f,2f\) or later. The other columns follow from the first positions \(f,2f,q\). This also proves that \(4f\) is occupied. Since \(ub<1\), the row at \(3f\) needs some contribution besides \(ub\). Each such term adds to \(k,\ell\) or \(g\) at \(4f\) by \eqn{late}, even if it came from labels between multiples of \(f\).

\subsection{Five possible orders of appearance}\label{sec:list}

We now determine a finite list of \emph{weight tables}, keeping only the cubic for \(a\) and the coordinates of \(u,v\) in \(1,a,a^2\). All eight products in \eqn{row} then follow. To see why the list is finite, regard \(a\) temporarily as an indeterminate \(X\) and put \(b=1-X\). We obtain a nonzero polynomial in \(X\) in each case. Every list of extra terms below means every multiset of the indicated types that fits the remaining places in a row, excluding simultaneous extra terms \(a,b\).

We cannot have \(p>2f\), since \(w\) would be the only term at \(2f\) with a quadratic coordinate. If \(p<2f\), then \(p=q\), since the first \(u\) cannot be completed by \(a,b\) alone. This leaves the following five cases.

\paragraph{I. \(p=q<2f\).}
At \(p\) each new weight occurs once. After exchanging dice if needed, \(u+v=1-ha\) with \(h=0,1,2\). At \(2f\) one \(w\) occurs, with possible extra terms \(a,b,u,v\). The counts of \(u,v\) must differ, since equal counts would leave the quadratic term of \(w\) uncanceled. These two equations give \(u,v\) as quadratic polynomials with opposite nonzero leading coefficients. At \(p+f\) there is one \(ub\) and one \(av\), with possible extras \(a,b,u,v,w\). The two cubic terms add.

\paragraph{II. \(p=q=2f\).}
At \(2f\) we have \(u+v=1-w-Ea-Gb\), with \(E+G\le1\). At \(3f\) there is one \(ub\) and one \(av\), with possible extras \(a,b,u,v,w\). Eliminating \(v\) gives the coefficient \(1-2X+r-y\) on \(u\). Thus both weights have a common linear denominator, nonzero at \(a\). Their numerators have leading term \(-X^3\) with this denominator. At \(4f\) the product \(uv\) occurs once, with any of the other seven types in \eqn{row} as extras. After clearing the squared denominator, \(uv\) contributes degree six and all other terms have degree at most five.

\paragraph{III. \(p=2f<q<3f\).}
Use \eqn{U}. At \(q\) a single \(v\) occurs with possible extras \(a,b,u,w\), making \(v\) quadratic. At \(3f\) a single \(ub\) supplies the cubic term, with extras from \(a,b,u,v,w\).

\paragraph{IV. \(p=2f,\ q=3f\).}
Use Section~\ref{sec:late}. At \(3f\) we have
\[
                 v=1-ub-cw-i_{3f}a-j_{3f}b-r_{3f}u .
\]
This expression for \(v\) is monic cubic in \(X\). At \(4f\) insert \eqn{late} with extras \(a,b,u,v\). The term \(av\) makes the polynomial monic of degree four.

\paragraph{V. \(p=2f,\ q>3f\).}
At \(3f\) the same equation has zero in place of \(v\) on the left, giving the cubic. At \(q\) solve for the single \(v\) with possible extras \(a,b,u,w,ub\). We do not need to know how far beyond \(3f\) the first \(v\) occurs.

\subsection{Which tables can supply the required rows?}\label{sec:tests}

The program \ck{checks/candidates.py} retains the monic integral cubic factors \(m\) with negative discriminant and \(m(0)<0<m(1)\). Each has a unique real root in \((0,1)\), and none has a rational root by the rational root theorem. These conditions are necessary by Theorem~\ref{thm:field} and integrality of \(a\). Reduce \(u,v\) modulo \(m\), discard zero quadratic coordinates and test \(0<u,v<1\) by rational bisection. The tests terminate because neither weight can equal zero or one. This gives 518 distinct tables, recording every case that produces each table.

For each table we enumerate the rows in \eqn{row} by clearing denominators and comparing the three integer coordinates. A table must supply every cell, since every class is nonempty. This eliminates 404 tables.

\paragraph{Why merge classes?}
Consider the candidate
\[
       a^3-4a^2+5a-1=0,\qquad u=1-3a+a^2,\qquad v=2a-a^2 .
\]
It arises in cases I and III. Try case I, where \(p=q<2f\). Below \(2f\) a nonunit row can use only \(a,b,u,v\), since two lighter labels already sum to at least \(2f\). The only such rows are \(a+b\) and \(a+u+v\). In the second row \(i=1\) and \(j=0\), so we cannot infer \(PJ=FQ\) below \(2f\).

Both rows satisfy \(i=j+y\). Count the \(b\) and \(v\) labels together on the second die. Taking \(U=P,\ V=Q+S\) now gives \(UJ=FV\) below \(2f\). All 14 nonunit rows of this table satisfy \(k+g\le1\), so \(UV=PQ+PS\) is binary. Lemma~\ref{lem:copy} gives \(i_{2f}\le1\). At \(2f\) we need exactly one \(ab\) and none of \(ub,av,uv\). The only such row is \(2a+u+ab\), which requires \(i_{2f}=2\). This rules out case I for this table. We test case III separately.

\paragraph{The tests for each order.}
The program \ck{checks/prefix.py} tests each applicable case.
\begin{itemize}
\item In case I require the forms at \(p,2f,p+f\) above. Try all four choices \(U=P+\alpha R,\ V=Q+\beta S\), with \(\alpha,\beta\in\{0,1\}\). The indicators remain binary by disjointness. If every available row with \(k=\ell=g=z=0\) satisfies \(i+\alpha r=j+\beta y\), then \(UJ=FV\) below \(2f\). If also every row satisfies \(k+\alpha\ell+\beta g+\alpha\beta z\le1\), then \(UV\) is binary. For each such choice Lemma~\ref{lem:copy} requires \(i+\alpha r\le1,\ j+\beta y\le1\) at \(2f\).
\item In case II require the stated rows at \(2f,3f,4f\).
\item In case III require the rows at \(2f,3f\). If \(k\le1\) on every row with \(\ell=g=z=0\), Lemma~\ref{lem:copy} with \(P,Q\) gives \(E=0,G\le1\) in \eqn{U}. Require rows at \(q,q+f\) satisfying \eqn{delta}--\eqn{next} for one of the five triples. Here we use \(k_q=D_d+2\delta\) and the listed \(r_q\).
\item In cases IV and V require the shapes at \(2f,3f,4f\) from Section~\ref{sec:late}, including \eqn{late}.
\end{itemize}

These are necessary tests. We allow one row pattern to serve several totals and keep a table if any of its cases passes, even if the rows differ from those used to generate it. The tests eliminate another 77 tables.
\paragraph{Where the introductory example comes from.}
Among the remaining 37 tables, consider case II with the following choices at \(2f,3f,4f\), in order.
\[
             u+v+w=1,\qquad u+ub+av=1,\qquad u+v+av+uv=1.
\]
The first two give \(2bu=1-a(1-w)=b(1+a^2)\), so \(u=(1+a^2)/2\) and \(v=b^2/2\). The third asks for \(v(a+u)=ab\), or \(b(1+a)^2=4a\). This is exactly the cubic in Section~\ref{sec:handintro}. The equations tell us which weights would work on these three rows. To rule them out we must look at the other pairs of labels that rolling the dice would produce.

\Needspace{14\baselineskip}
\section{Counting the same pairs twice}\label{sec:crossing}

Suppose two dice have labels \(2,5\) and \(4,7\), respectively. The two ways to make \(9\) force two ways to make the difference \(-2\). Simply exchange the second-die labels.
\begin{center}
\includegraphics[width=.84\linewidth]{paper/crossing.pdf}
\end{center}
The operation reverses itself. In general,
\begin{equation}\label{eq:cross}
                  i+j=i'+j'\qquad\Longleftrightarrow\qquad i-j'=i'-j .
\end{equation}
Thus unordered pairs of distinct representations on sums correspond bijectively to unordered pairs on differences. We used this exchange to count ties in~\cite[\S5]{values} and to count pairs by cell in~\cite[\S\S5.3--5.4]{four}. In \eqn{squares} we counted each pair by the product of its weights. Here we keep track of the two cells it occupies in \eqn{grid}. We can then give some kinds of pairs more weight than others.

\subsection{Ruling out the example from the introduction}\label{sec:hand}

For this example only, name the cells by their weights, abbreviating \(ab,ub,av,uv\) to \(w,L,G,Z\), respectively. A list such as \((u,v)\) means two representations, one from each indicated cell. A single \(Z\) means one representation. The cells are arranged as follows.
\[
\begin{array}{c|ccc}
 &1&b&v\\ \hline
 1&1&b&v\\
 a&a&w&G\\
 u&u&L&Z
\end{array}
\]
For \(a^3+a^2+3a=1,\ u=(1+a^2)/2,\ v=(1-a)^2/2\), the coordinates of twice the cell weights are
\[
\begin{array}{c|rrrrrrrr}
 &a&b&u&v&w&L&G&Z\\\hline
 1   &0& 2&1& 1& 0&0& 1&-1\\
 a   &2&-2&0&-2& 2&2&-2& 4\\
 a^2 &0& 0&1& 1&-2&2&-3& 1 .
\end{array}
\]
Add at most four columns, allowing repetitions, to obtain \((2,0,0)\). This gives just the six nonunit rows below, including the four in \eqn{sample}. There are \(\binom{12}4-1=494\) nonempty multisets to test, as checked by \ck{checks/check\_example.py}.
\begin{equation}\label{eq:scores}
\begin{array}{c|cccccc}
\text{Row}& (u,L,G)&(u,v,G,Z)&(u,v,w)&(a,v,L,G)&(a,v,v,w)&(a,b)\\\hline
\text{Score}&1&2&1&0&0&0
\end{array}
\end{equation}

To rule out the only row containing \(Z\), start on the difference side. On differences, \(Z\) can have at most one partner from the first column \(1,a,u\). Indeed, two representations from that column would cross back to two from the same column on a sum, even if they came from the same cell. No row permits this. Thus if we count the pairs
\[
                      (1,Z),\quad (a,Z),\quad (u,Z)
\]
on a difference and subtract the number of \(Z\)'s there, the result is nonpositive.

Crossing these pairs back gives \((v,u),(G,u),(u,Z)\) on sums. Count these pairs and again subtract the number of \(Z\)'s. This gives the scores in \eqn{scores}. In particular the row containing \(Z\) earns three points and loses one. The unit row scores zero. The scores over all sums and over all differences have the same total by \eqn{cross}, since each \(Z\) is also subtracted once on each side. Every score must therefore be zero. This rules out the only row that could accommodate a \(Z\), although every label of weight \(u\) must pair with every label of weight \(v\).

The limit of four matters even here. Since \(u=a+v\), the equality \(u+v+av+uv=1\) also gives
\[
                       a+2v+av+uv=1 .
\]
This five-term row contains one \(Z\) and no \(u\), so it scores \(-1\). The argument needs a nonnegative score on every allowed row, so it fails at five. A counterexample would still have to balance every other total with the same two dice.

\subsection{Integer inequalities for all remaining tables}

For a sum row record the nine counts of cells, then the 45 counts of unordered pairs of distinct representations by cell, including two from the same cell. Call this vector \(V_+\). For a difference row form \(V_-\) the same way, except that in the pair counts we first exchange the two second-die classes. The single counts agree in aggregate because both sides count each ordered pair of labels once. The pair counts agree by \eqn{cross}. Hence
\[
                \sum_{\text{sums}} V_+ = \sum_{\text{differences}} V_- .
\]
A certificate is an integer vector \(c\) such that \(c\cdot V_+\ge0\) on every remaining sum row and \(c\cdot V_-\le0\) on every possible difference row. As in the example, we may delete every sum row with positive score. Deleting the unit row ends the argument since the least total requires it. Otherwise we repeat the tests of Section~\ref{sec:tests} and, if needed, apply a second certificate.

\paragraph{How to check all differences.}
We have no bound on the number of representations of a difference. Its set of occupied cells is nevertheless one of the \(2^9-1\) nonempty subsets of the grid. Retain a subset only if each pair of different cells crosses to a pair in some remaining sum row. A cell can repeat only if some sum row admits it twice.

For each step the certificate specifies a threshold \(h\). Try multiplicities from one to \(h\) for the cells allowed to repeat and one for the others. For such a vector of multiplicities \(n\), let \(I\) consist of the repeatable cells at \(h\). Check the following vectors for nonpositive scores.
\begin{itemize}
\item The vector \(V_-(n)\) itself.
\item For \(i\in I\), the increment \(V_-(n+e_i)-V_-(n)\) from one further copy of cell \(i\).
\item For each unordered pair \(i,j\in I\), allowing \(i=j\), the unit vector for the pair coordinate obtained by crossing \(i,j\).
\end{itemize}
Indeed, clip any larger multiplicities at \(h\), leaving \(d_i\) extra copies of cell \(i\). The one-copy increments, taken \(d_i\) times, count the new copies and their pairs with the old ones. Only pairs among new copies remain. They contribute the last vectors with coefficients \(d_id_j\) for \(i\ne j\) and \(\binom{d_i}{2}\) for \(i=j\). All these coefficients are nonnegative.

\Needspace{6\baselineskip}
The program \ck{checks/verify.py} checks the 41 inequalities in \ck{checks/certificates.json} by integer arithmetic. Thirty-three tables require one inequality each and four require two. We use \(h=1\) in 39 steps and \(h=2\) in two. Every table fails a necessary condition. Thus both dice must be fair, and the unique representation of the minimum forces every attainable sum to have one representation. This proves Theorem~\ref{thm:five}.

\section{Verification}

From the root of the extracted \path{letac-three-probabilities-checks-v1.zip} or the directory \path{letac-three-probabilities} in the \href{https://github.com/twinheterodox/combinatorics-and-probability}{project repository}, run \ck{python3 checks/run.py} with Python 3.10 or later, SymPy installed and assertions enabled. All paths start there.

Section~\ref{sec:fiveeq} uses both factorization and integer interpolation. For Sections~\ref{sec:tables}--\ref{sec:crossing}, \ck{checks/replay.py} rebuilds the 518 tables separately, compares the rows and checks the certificates as quadratic inequalities. It needs fewer initial row tests. Only the search for certificates uses linear programming. The program \ck{checks/check\_example.py} checks both the grouping in Section~\ref{sec:tests} and the scores in Section~\ref{sec:hand}.

An independent AI audit covered the mathematics and exposition of the preceding 16-page draft of December 17, 2026. The auditor reproduced the main calculations and verified all 41 certificates with separate code.

\appendix
\section{A relation among three class indicators}\label{sec:indicators}

We prove the assertion used in Lemma~\ref{lem:six}. Let \(P_0,P_1,P_2\) be nonzero binary polynomials with disjoint supports in order of first occurrence. Assume that \(P_0\) contains both endpoints \(0,m\) of the union. Let \(f\) be the first index of \(P_1\) and set \(y=x^f\). We claim that a dependence among the six products \(P_iP_j\), \(i\le j\), forces one of the patterns
\begin{equation}\label{eq:patterns}
 (P_0,P_1,P_2)=
 \begin{cases}
 (1+y^4,\ y+y^3,\ y^2)L,\\
 (1+y^5,\ y+y^4,\ y^2+y^3)L
 \end{cases}
\end{equation}
for a binary polynomial \(L\) with \(L_0=1\). In both cases the degrees of \(P_0,P_1\) differ by \(f\), as required.

\subsection{The first possible deviation}

If \(p\) is the first index of \(P_2\), the products begin at \(0,f,p,2f,p+f,2p\). For a dependence the two earliest terms used must cancel. The only possible tie is \(p=2f\), and the two initial coefficients there are one. Thus
\begin{equation}\label{eq:quadratic}
                     P_1^2=P_2(P_0+cP_1+dP_2).
\end{equation}
Put \(F=P_0,\ G=P_1/y,\ H=P_2/y^2\). Each is binary and begins with one. Subscripts below zero give zero. Below degree \(f\) we have \(G^2=HF\) coefficient by coefficient. At a first discrepancy this would give \(2G_i=H_i+F_i\), forcing the three digits to agree. At degree \(f\), disjointness gives \(F_f=G_f=0\), whence \(c=-H_f=-\lambda\) for \(\lambda\in\{0,1\}\).

The square in \eqn{quadratic} makes a new term enter twice in one class and once in another. To see this directly, set \(Z=G/H+\lambda y\). Then
\[
         G=H(Z-\lambda y),\qquad F=H(Z^2-\lambda yZ-dy^2).
\]
We have \(Z=1\) through degree \(f\). At a first change in \(f<i<2f\),
\[
 G_i=D+Z_i,\qquad F_i=D+2Z_i,\qquad D=H_i-\lambda H_{i-f}.
\]
If \(D=-1\), then \(G_{i-f}=H_{i-f}=1\), so \(F_i=0\) by disjointness, contrary to \(F_i=2G_i+1\). Otherwise \(D\) is binary, forcing \(Z_i=0\). Hence \(Z=1\) below degree \(2f\).

Write \(e=Z_{2f}\). Since \(F_{2f}=0\),
\[
             G_{2f}=H_{2f}+e-\lambda^2,\qquad d=H_{2f}+2e-\lambda^2 .
\]
If \(\lambda=1\), then \(H_f=1\) forces \(G_{2f}=0\). These formulas leave \(e\in\{-1,0,1\}\).

\paragraph{If \(e=0\).}
Put \(M=P_0+\lambda P_1+(d+\lambda^2)P_2\). This is binary since \(d+\lambda^2=H_{2f}\). By \eqn{quadratic},
\[
                        P_2M=(P_1+\lambda P_2)^2 .
\]
After dividing out the initial monomials, the three binary factors coincide by Long's binary square argument~\cite[\S4]{long}. Indeed the same first-discrepancy test \(2G_i=H_i+F_i\) now runs to every degree. This gives \(P_1+\lambda P_2=yM\), impossible since \(M\) contains \(m\).

\paragraph{If \(e=-1\).}
Now \(\lambda=0,\ H_{2f}=1,\ d=-1\), so
\[
                   F=2G-H+y^2H+(G-H)^2/H.
\]
The last term begins with \(x^{4f}\), with coefficient one. Therefore \(F_{4f}\ge-1+1+1=1\), although \(P_2\) already contains \(4f\).

\subsection{Why the pattern must continue}

We are left with \(e=1\) and \((\lambda,d)=(0,2)\) or \((1,1)\). Set \(T=1-\lambda y+y^2\). We know \(G=TH\) through degree \(2f\). A first failure later could occur only if two copies of a pattern overlap. We show that such an overlap would force a negative digit two steps further on.

Let \(E=G-TH\) and suppose its first nonzero coefficient is \(E_n=\epsilon\), \(n>2f\). We use two versions of \eqn{quadratic},
\begin{equation}\label{eq:both}
\begin{aligned}
 F&=(T^2+\lambda yT-dy^2)H+(2T+\lambda y)E+E^2/H,\\
 F&=(2T+\lambda y)G-(T^2+dy^2)H+E^2/H .
\end{aligned}
\end{equation}
The last term vanishes through degree \(n+2f\) since \(2n>n+2f\).

\paragraph{The case \(\lambda=0,\ d=2\).}
The first line gives \(F_n=H_n+H_{n-4f}+2\epsilon\). Thus \(\epsilon=-1\) and \(H_n=H_{n-4f}=1\). As \(G_{n-2f}=H_{n-2f}+H_{n-4f}\le1\), we have \(H_{n-2f}=0\) and \(G_n=0\). The second line gives
\[
        F_{n+2f}=2G_{n+2f}+2G_n-H_{n+2f}-4H_n-H_{n-2f}<0.
\]
Hence \(E=0\). Substitution gives the first pattern in \eqn{patterns} with \(L=H\).

\paragraph{The case \(\lambda=1,\ d=1\).}
Put \(L=H/(1+y)\), initially as a formal series. Then \(TH=(1+y^3)L\) and \((T^2+yT-y^2)H=(1+y^5)L\). For \(i<n\),
\[
             H_i=L_i+L_{i-f},\qquad
             G_i=L_i+L_{i-3f},\qquad F_i=L_i+L_{i-5f}.
\]
Inductively \(L_i\) is binary. It is at most one since \(H_i\le1\). If negative, it would require \(L_{i-f}=L_{i-3f}=1\), making both \(G_{i-f}\) and \(H_{i-2f}\) positive. This puts \(i\) in two classes.

At \(n\) we have \(-1\le L_n\le1\) and \(F_n=L_n+L_{n-5f}+2\epsilon\). A positive \(\epsilon\) would force \(L_n=-1\) and \(F_n=1\). But then \(L_{n-f}=1\) would give \(G_{n-f}=1\), contradicting disjointness. Thus \(\epsilon=-1\) and \(L_n=L_{n-5f}=1\).

The copy starting at \(n-5f\) already occupies \(n-4f,n-3f,n-2f,n-f\) in classes \(1,2,2,1\), respectively. Consequently \(L_{n-jf}=0\) for \(1\le j\le4\), since a one there would also place that label in class zero. It follows that
\[
 H_n=1,\qquad H_{n-f}=H_{n-2f}=H_{n-3f}=0,\qquad G_n=G_{n-f}=0 .
\]
Also \(G_{n+f}=0\) since \(P_2\) contains \(n+2f\). In the second line of \eqn{both} we have \(2T+y=2-y+2y^2\) and \(T^2+y^2=1-2y+4y^2-2y^3+y^4\). Thus
\[
                      F_{n+f}=2-H_{n+f}.
\]
This forces \(H_{n+f}=1\), hence \(G_{n+2f}=0\) by disjointness. The next step gives \(F_{n+2f}=-H_{n+2f}+2-4<0\).

Again \(E=0\). The induction showing \(L_i\in\{0,1\}\) now runs to every degree. Since \(H=(1+y)L\) has finite support, so does \(L\). This gives the second pattern in \eqn{patterns} and completes the proof.

\Needspace{22\baselineskip}

\end{document}